\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{123D62}
\usepackage[colorlinks,allcolors=navy]{hyperref}
\hypersetup{pdftitle={When a Missing Table Makes Nonlinear Estimation Necessary},
 pdfauthor={Ryan Saklad}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\All}{\mathrm{All}}
\newcommand{\Fair}{\mathrm{Fair}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\title{When a Missing Table Makes\\Nonlinear Estimation Necessary}
\author{Ryan Saklad}
\date{}
\begin{document}
\maketitle
\begin{abstract}
An independent lottery selects one of $d$ exact linear reports on an unknown vector in a compact convex set. We estimate a linear functional, averaging squared error over the lottery before maximizing over vectors. Classical one-report theory, applied to each report, bounds the cost of restricting the estimate to be affine by a factor of $d$. We prove that this factor is attained. For every $d$ there are a simplex and $d$ reports such that every lottery with positive probabilities admits a linear target attaining it. On a simplex where the reports hide orthogonal sign patterns, the affine risk is a sum and the unrestricted risk is its largest term. For example, a survey asks three yes/no questions and loses one pairwise table uniformly at random. To estimate the share answering all three alike, the product of the two reported agreement shares has optimal risk $1/48$, against $1/16$ for affine rules. Polynomial rules attain the optimum throughout the sign model, but no fixed degree suffices for every $d$. On centrally symmetric convex sets the factor is at most $(1/2+\sqrt2/3)d<0.972d$ for $d\ge2$, and $d/2$ occurs.
\end{abstract}

\section{Introduction}\label{sec:intro}
A survey asks three yes/no questions. It publishes the $2\times2$ table of joint answers for every pair of questions and keeps the three-way table private. Entries are exact population shares. We allow any probability distribution over answer patterns, with no sampling error. One of the three pairwise tables is lost on its way to us. Which one is decided by a uniform random draw that does not depend on the answers. From the two tables that do arrive we want $\theta$, the share of respondents who gave the same answer to all three questions.

Write $g_{jk}$ for the share of respondents whose answers to questions $j$ and $k$ agree, the \emph{agreement share} of the two questions. It is the sum of the two diagonal entries of their table. Code the answers as $x_j=\pm1$. The indicator of $x_1=x_2=x_3$ is $(1+x_1x_2+x_1x_3+x_2x_3)/4$, and the mean of $x_jx_k$ is $2g_{jk}-1$, so
\begin{equation}\label{eq:theta}
 \theta=\tfrac12\,(g_{12}+g_{13}+g_{23}-1).
\end{equation}
With all three tables $\theta$ is known. Suppose the table for questions $2$ and $3$ is the lost one, so that $g_{23}$ is unknown.

\paragraph{A weighted combination.}
One simple rule puts $1/2$ in place of the unknown share and reports $\tfrac12(g_{12}+g_{13})-\tfrac14$. Such an \emph{affine} rule adds an intercept to a weighted sum of the entries that arrived. The target minus this estimate is $(g_{23}-1/2)/2$. The squared error is at most $1/16$, and it equals $1/16$ on every draw when every respondent gives the same answer to all three questions. Proposition~\ref{prop:three} shows that no choice of intercepts and weights has a smaller worst case, even one tailored separately to each of the three possible reports.

\paragraph{A product.}
The two tables that arrive share question $1$. Multiply their agreement shares and report $g_{12}\,g_{13}$. When the tables do not change if every answer is reversed, this is the estimate that treats the answers to questions $2$ and $3$ as independent given the answer to question $1$, a standard assumption in statistical matching \cite[pp.~69--71]{conti}. If every respondent gives the same answer to all three questions, the product is $1$, which is correct. \par To see what limits the accuracy of any estimate, consider two populations. In population $A$ half of the respondents answer all three questions alike, and the other half give questions $2$ and $3$ one answer and question $1$ the other. In population $B$ half answer question $2$ differently from the other two questions and half answer question $3$ differently from the other two. In each half of each population as many respondents say yes to question $1$ as no.\par Then every entry of the table for questions $1$ and $2$ is $1/4$ in both populations, and likewise for questions $1$ and $3$. If the table for questions $2$ and $3$ is lost, $A$ and $B$ produce the same report, yet $\theta=1/2$ in $A$ and $\theta=0$ in $B$. Any rule whatsoever returns one number for both, and so errs by at least $1/4$ on one of them. That draw has probability $1/3$. Hence every rule has mean squared error at least $1/48$ on $A$ or on $B$. The product returns $1/4$ on this draw. On the other two draws it is exact on both populations, since $g_{23}$ is $1$ in $A$ and $0$ in $B$. Its mean squared error is therefore $1/48$ on each, and Proposition~\ref{prop:three} shows that this is its worst case.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
Rule when the table for questions $k,l$ is lost & Worst mean squared error & Its square root\\
\midrule
Best affine rule, $\tfrac12(g_{ik}+g_{il})-\tfrac14$ & $1/16$ & $0.250$\\
Midpoint of the values of $\theta$ consistent with the report & $1/36$ & $0.167$\\
Product $g_{ik}\,g_{il}$ & $1/48$ & $0.144$\\
\midrule
Lower bound for every rule & $1/48$ & $0.144$\\
\bottomrule
\end{tabular}
\caption{Three questions, one of three pairwise tables lost uniformly at random. The worst case is over all populations. Here $i$ is the question that the two arriving tables share.}\label{tab:three}
\end{table}

So the best weighted combination has three times the worst mean squared error of the product, and three is the number of possible reports. The second line of Table~\ref{tab:three} is a warning. The values of $\theta$ consistent with a report form an interval, and its midpoint minimizes the worst error for that report taken alone. If the two tables do not change when every answer is reversed, and $g$ and $h$ are their agreement shares, the interval runs from $\max(0,g+h-1)$ to $\min(g,h)$. As a rule for all three reports the midpoint is not minimax. Suppose that a third of the respondents answer all three questions alike, a third give question $1$ an answer different from their other two answers, and a third do the same with question $2$, each group being split evenly between a pattern and its reversal. Then the midpoint errs by $1/6$ whichever table is lost, and the product by $1/9$. In statistical terms the identity of the lost table is an ancillary statistic. Brown \cite{brown} showed that an estimate admissible for each value of such a statistic can be inadmissible when the statistic is random, and He \cite{he} that minimaxity can fail in the same way. Foster and George \cite{fostergeorge} give a simple example for admissibility.

\paragraph{Who moves first.}
The population is fixed before the draw, and the draw is independent of it. The rule sees which table is lost and the exact entries of the other two, and nothing else. It may use a different formula for each of the three cases. Success means a small mean squared error, averaged over the draw, at the worst population. The order of moves is essential. If the population could be chosen after the lost table is known, both the best affine rule and the best rule of any kind would have risk exactly $1/16$ (Theorem~\ref{thm:chain}). The product gains because its largest errors on the separate draws cannot all occur at one population. Population $A$ is hard only when the table for questions $2$ and $3$ is lost.

\paragraph{The general question and the answer.}
A population $p$ lies in a known compact convex class $K$. A lottery with $d$ possible outcomes and known probabilities $\pi_1,\dots,\pi_d$, independent of $p$, selects which exact linear report $A_ip$ arrives. We want a linear functional $b(p)$. Write $L$ for the least worst-case mean squared error of affine rules and $R$ for that of all rules. Then $L\le dR$. Theorem~\ref{thm:chain} gives this short consequence of classical one-report theory. Our question is whether the factor can be attained, even when the probabilities are prescribed.

\begin{thm}[The factor $d$ is attained]\label{cor:sharp}
Let $d\ge1$ and let $r\ge\max(3,d)$ be odd. A survey of $r$ yes/no questions has, for each question, a table of the joint answers to the other $r-1$ questions. For $i=1,\dots,d$ let report $i$ consist of all these tables except the one that omits question $i$. On the simplex of all distributions of the $r$ answers, the following holds for all positive probabilities $\pi_1,\dots,\pi_d$ with sum one.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Some linear target with values in $[0,1]$, which depends on the probabilities, has $L=dR>0$.
\item The share answering every question alike has $R>0$ and $L/R=1/\max_i\pi_i$. In particular $L=dR$ if the lottery is uniform.
\end{itemize}
\end{thm}

For $d=r=3$ this is the survey described above. The survey and the reports do not depend on the probabilities. In the first case we give greater weight to quantities hidden by rare losses. In the second, one affine rule and one nonlinear rule are each best of their kind simultaneously for all choices of the probabilities.

For one report, Smolyak's lemma gives an optimal linear rule on a convex class symmetric about the origin \cite{bakhvalov}. Sukharev \cite{sukharev} proved the affine result on general convex classes. Some other experiments have small universal bounds. For a linear functional in Gaussian white noise on a convex class the corresponding factor is at most about $1.25$ \cite{donoho,cailow}. For random samples of coordinates in a box, Chen, Valiant and Valiant \cite{cvv} conjectured a small constant and Saklad \cite{means} obtained the sharp factor $\pi/2$. On other symmetric convex classes random samples of coordinates can make the ratio arbitrarily large \cite[arXiv version, pp.~6--7]{heinrichnovak}. Section~\ref{sec:related} compares the observation models.

\paragraph{Contents.}
The survey with three questions illustrates how a nonlinear rule shares its error across draws. Theorem~\ref{thm:signs} computes both risks on a simplex when each report hides one of several balanced orthogonal sign patterns. Theorem~\ref{thm:panels} applies it to surveys with any odd number of questions, even if each question is known to split the population equally. When every population is possible, one table per draw gives no gain and two suffice for the full factor (Propositions~\ref{prop:hist} and~\ref{prop:match}).

Passing from the survey simplex to the convex hull of that simplex and its negative changes the ratio for $d\ge2$ equally likely losses to $d/2$. No centrally symmetric compact convex class attains $d$ for $d\ge2$ (Section~\ref{sec:symmetric}). Fixing the number of respondents instead can make the ratio exceed $d$. Section~\ref{sec:finite} gives the exact risks for three evenly split questions at every even population size. Finally, Section~\ref{sec:poly} shows that polynomial rules attain the optimum of Theorem~\ref{thm:signs}, although no fixed degree works for all surveys.

\section{The survey with three questions}\label{sec:three}
For $i=1,2,3$ call the table of the two questions other than $i$ \emph{table $i$}.

\begin{prop}[Three questions]\label{prop:three}
Let table $i$ be lost with probability $\pi_i$, for $i=1,2,3$, and let every population be possible. The minimax risk of affine rules is $1/16$, attained by putting $1/2$ for the missing agreement share in \eqref{eq:theta}. The minimax risk of arbitrary rules is $\max_i\pi_i/16$, attained by the product of the two reported agreement shares.
\end{prop}
\begin{proof}
Say that a respondent has type $0$ if her three answers agree and type $j$ if her answer to question $j$ differs from her other two answers. Let $p_0,p_1,p_2,p_3$ be the shares of the four types. Then $\theta=p_0$ and $g_{jk}=p_0+p_l$ whenever $\{j,k,l\}=\{1,2,3\}$. Throughout, $\{i,k,l\}=\{1,2,3\}$ and table $i$ is the lost one.

\emph{Affine rules.} By \eqref{eq:theta} the stated rule has error $(g_{kl}-1/2)/2$, so its risk is at most $1/16$. Conversely, let $P_a$ be the population in which everyone has type $a$, half with each of the two answer patterns of that type. The mixtures $\tfrac12(P_0+P_i)$ and $\tfrac12(P_k+P_l)$ have the same two reported tables, with all entries $1/4$. An affine rule is affine in the population. Its estimates $t_a$ at $P_a$ when table $i$ is lost therefore satisfy $t_0+t_i=t_k+t_l$. Since $\theta(P_0)=1$ and $\theta(P_a)=0$ otherwise, the errors $e_a=\theta(P_a)-t_a$ satisfy $e_0+e_i-e_k-e_l=1$, and so $e_0^2+e_i^2+e_k^2+e_l^2\ge1/4$. Averaging over the draw, the mean of the risks at $P_0,\dots,P_3$ is at least $1/16$.

\emph{All rules.} The two mixtures above have the same report when table $i$ is lost, and $\theta$ equals $1/2$ and $0$ on them. As for $A$ and $B$, any rule has risk at least $\pi_i/16$ at one of them. For the product,
\[
 g_{ik}\,g_{il}=(p_0+p_l)(p_0+p_k)=p_0(1-p_i)+p_kp_l=\theta-(p_0p_i-p_kp_l).
\]
The three splittings $\{0,i\}\cup\{k,l\}$ of the four types contain each of the six pairs of types once. Since $(x-y)^2\le x^2+y^2$ for $x,y\ge0$,
\[
 \sum_{i=1}^3(p_0p_i-p_kp_l)^2\ \le\ \sum_{a<b}p_a^2p_b^2 .
\]
Let $u=p_c$ be the largest share. Every product $p_ap_b$ is at most $u^2$, so the right side is at most
\[
 u^2\sum_{a\ne c}p_a^2+u^2\!\!\sum_{\substack{a<b\\ a,b\ne c}}\!\!p_ap_b
 \ \le\ u^2\Bigl(\sum_{a\ne c}p_a\Bigr)^2=u^2(1-u)^2\le\frac1{16}.
\]
The risk of the product is $\sum_i\pi_i(p_0p_i-p_kp_l)^2\le\max_i\pi_i/16$.
\end{proof}

For the uniform draw the two risks differ by the factor three. If only two of the tables can be lost, with equal probabilities, they differ by the factor two.

\paragraph{The midpoint rule.}
Its worst risk is $\max(\max_i\pi_i/16,\,1/36)$ for every choice of the probabilities. To see this, let table $i$ be lost and split the respondents by their answer to question $i$. Within each group the report fixes the margins of the $2\times2$ table of the other two answers. The consistent tables form a segment, along which the two cells with equal answers move against the two cells with unequal answers. At the midpoint, the true share of respondents with three equal answers minus its estimate is half the smaller cell with equal answers minus half the smaller cell with unequal answers. The error of the rule is the sum over the two groups, taking every cell as a share of the whole population. Finding the smaller cells takes two comparisons in each group, one between the two cells with unequal answers and one between the two cells with equal answers.

Each comparison is between two answer patterns that differ in exactly two answers, so both have the same product $x_1x_2x_3$. The four patterns with a given product are one of each type, and over the three draws each of their six pairs is compared once. Fix a weakly decreasing order of the four shares with product $1$ and the order of the four shares with product $-1$. On the set of these populations the errors are linear, so the risk is convex and is largest at an extreme point. These extreme points are uniform on the first $n\le4$ patterns of one order and zero elsewhere. Indeed, within each order $a_1\ge\cdots\ge a_4\ge a_5=0$, assign mass $n(a_n-a_{n+1})$ to the uniform law on the first $n$ patterns. The two decompositions together give a convex combination reproducing every share. If $p_a$ is the share of the pattern of type $a$ among them, the error is $\tfrac12(\min(p_0,p_i)-\min(p_k,p_l))$ when table $i$ is lost. It vanishes on every draw if $n$ is $1$ or $4$. For $n=2$ it is $\pm1/4$ on one draw and zero on the other two. For $n=3$ it is $\pm1/6$ on every draw. So the largest risks are $\max_i\pi_i/16$ and $1/36$.

\section{The ratio is at most the number of possible reports}\label{sec:chain}
Let $V$ be a finite-dimensional real vector space and $K\subset V$ a nonempty compact convex set of \emph{populations}. Let $\pi_1,\dots,\pi_d$ be positive with sum one. These are the probabilities of the $d$ possible reports, and they are known. \emph{Draw $i$} is the event that report $i$ arrives. For each $i$ let $A_i$ be a linear map from $V$ to a finite-dimensional real vector space $W_i$, and let $b$ be a linear functional on $V$. A \emph{rule} is a family $a=(a_1,\dots,a_d)$ of real functions, $a_i$ being defined on $A_i(K)$. No regularity is required. Its risk at $p$ and the two minimax risks are
\[
 \rho(a,p)=\sum_{i=1}^d\pi_i\bigl(a_i(A_ip)-b(p)\bigr)^2,\qquad
 R=\inf_a\sup_{p\in K}\rho(a,p),\qquad
 L=\inf_{a\ \mathrm{affine}}\ \sup_{p\in K}\rho(a,p).
\]
A rule is affine if each $a_i$ is the restriction of $y\mapsto c_i+\ell_i(y)$ for a constant $c_i$ and a linear functional $\ell_i$ on $W_i$. The supremum over $p$ stands outside the sum over $i$ because one population faces all the draws. For each $i$ let
\[
 w_i=\max\{\,b(p)-b(p'): p,p'\in K,\ A_ip=A_ip'\,\}
\]
be the \emph{width} of report $i$, the largest difference of the target over two populations that report $i$ cannot tell apart.

\begin{thm}[Two-sided bound]\label{thm:chain}
In this setting
\begin{equation}\label{eq:chain}
 \max_i\frac{\pi_iw_i^2}4\ \le\ R\ \le\ L\ \le\ \sum_{i=1}^d\frac{\pi_iw_i^2}4\ \le\ d\,\max_i\frac{\pi_iw_i^2}4\ \le\ dR .
\end{equation}
If the population may be chosen after the draw is known, the minimax risk equals $\sum_i\pi_iw_i^2/4$ both for affine rules and for arbitrary rules.
\end{thm}

The third inequality is the classical fact about one report, applied to each report. We include a proof of that fact, Lemma~\ref{lem:affine}, to keep the paper self-contained. Its sources are given in Sections~\ref{sec:intro} and~\ref{sec:related}.

\begin{lem}[Affine recovery at half the width]\label{lem:affine}
Let $K$ be a nonempty convex subset of $V$, let $A$ be a linear map from $V$ to a finite-dimensional real vector space $W$ and $b$ a linear functional on $V$, and suppose that $w=\sup\{b(p)-b(p'):p,p'\in K,\ Ap=Ap'\}$ is finite. Then there are a constant $c$ and a linear functional $\ell$ on $W$ with
\[
 \abs{c+\ell(Ap)-b(p)}\le w/2\qquad\text{for all }p\in K .
\]
\end{lem}
\begin{proof}
Put $C=K-K$ and $U=\operatorname{span}A(C)$. The convex set
\[
 \{(Az,t):z\in C,\ t<b(z)\}\subset U\times\R
\]
excludes $(0,w)$. By finite-dimensional separation there is a nonzero functional $(y,t)\mapsto\alpha t-\ell(y)$ bounded above by $\alpha w$ on the set. The unbounded negative $t$ direction gives $\alpha\ge0$. If $\alpha=0$, then $\ell$ vanishes on $A(C)$ by symmetry, hence on $U$, a contradiction. Normalize to $\alpha=1$, extend $\ell$ linearly to $W$, and let $t$ tend to $b(z)$ for $z=p-p'$. This gives
\[
 \bigl(b(p)-\ell(Ap)\bigr)-\bigl(b(p')-\ell(Ap')\bigr)\le w\qquad\text{for all }p,p'\in K .
\]
Thus $h(p)=b(p)-\ell(Ap)$ varies by at most $w$ over $K$. Take $c=(\sup_Kh+\inf_Kh)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
The first inequality is the usual two-point argument. Fix $i$ and choose $p,p'\in K$ with $A_ip=A_ip'$ and $b(p)-b(p')=w_i$, which exist by compactness. A rule $a$ gives both the estimate $t=a_i(A_ip)$ on draw $i$, so
\[
 \rho(a,p)+\rho(a,p')\ \ge\ \pi_i\bigl((t-b(p))^2+(t-b(p'))^2\bigr)\ \ge\ \pi_iw_i^2/2 .
\]
One of the two risks is at least $\pi_iw_i^2/4$. The second inequality is trivial. For the third, apply Lemma~\ref{lem:affine} to each $A_i$. The resulting affine rule errs by at most $w_i/2$ on draw $i$ at every population. The last two inequalities are immediate.

If the population may depend on the draw, the risk of a rule is $\sum_i\pi_i\sup_{p\in K}(a_i(A_ip)-b(p))^2$. The two-point argument bounds the $i$th supremum below by $w_i^2/4$, and the affine rule just constructed attains it.
\end{proof}

\paragraph{Remarks.}
(a) \emph{Randomized rules.} If a rule also uses independent randomness and its worst risk is finite, its estimates have finite second moments. Replace each estimate by its mean. By convexity of the square this does not increase the risk at any population, and a mean of affine rules is affine. Neither $R$ nor $L$ changes.

(b) \emph{Compactness} in Theorem~\ref{thm:chain} only ensures that the widths are finite and attained. The theorem holds on any nonempty convex class with finite widths, using suprema and taking the two-point bound over all indistinguishable pairs. Lemma~\ref{lem:affine} also holds for arbitrary real vector spaces by algebraic Hahn--Banach.

(c) \emph{Convexity} cannot be dropped. Section~\ref{sec:finite} has finite classes with $R=0<L$.

(d) \emph{Each end is attained without a gap.} Let $A_i$ delete the $i$th coordinate of $p\in\R^d$, let $b(p)=\sum_jp_j$, and let $K$ be invariant under each reflection $p_i\mapsto-p_i$. The sum of the reported coordinates has risk $\sum_i\pi_ip_i^2$ at $p$. Under the uniform prior on the $2^d$ reflections of a fixed $p$ the sign of the hidden coordinate is independent of the report, so the Bayes risk is at least $\sum_i\pi_ip_i^2$. Hence $R=L=\max_{p\in K}\sum_i\pi_ip_i^2$. On the cube $[-1,1]^d$ this is $1$, the upper end. On the Euclidean unit ball it is $\max_i\pi_i$, the lower end. A gap of the full factor $d$ needs $R$ at the lower end and $L$ at the upper end for the same class. The next section shows that this happens.

(e) \emph{Attainment.} Both infima are attained, also on the classes of remark~(b). Lemma~\ref{lem:affine} gives an affine rule $a^0$ with finite worst risk $T$. If the worst risk of a rule $a$ is at most $T$ as well, then $\abs{a_i-a^0_i}\le2\sqrt{T/\pi_i}$ on $A_i(K)$. The rules satisfying these bounds form a product of compact intervals, on which the worst risk is a supremum of continuous functions and hence lower semicontinuous. This gives the assertion for $R$. For $L$, the differences $a_i-a^0_i$ of affine rules, as functions on $A_i(K)$, lie in a finite-dimensional space, where the same bounds define a compact set.

(f) \emph{Targets that depend on the draw.} The theorem and its proof hold without change if the target on draw $i$ is a linear functional $b_i$ and $w_i$ is computed from $b_i$.

\paragraph{A finite prior for affine rules.}
We will use the following least-squares description in Sections~\ref{sec:symmetric} and~\ref{sec:poly}. Let $\ell$ be a minimax affine rule, and let $e_i(p)=b(p)-\ell_i(A_ip)$ be its residuals, the target minus the estimate on draw $i$. There is a probability measure $\nu$ supported on finitely many worst populations for $\ell$ such that
\begin{equation}\label{eq:normal}
 \sum_i\pi_i\mathbb E_\nu e_i^2=L,\qquad
 \mathbb E_\nu e_i=0,\qquad \mathbb E_\nu[e_i(p)A_ip]=0 .
\end{equation}
Indeed, take the gradients in the affine coefficients of $\rho(\ell,p)$ at all $p$ where this risk is $L$. Their convex hull is compact and contains zero. Otherwise strict separation gives a direction in which the directional derivative is uniformly negative on the worst populations and hence on a neighborhood of them. A small step decreases risk throughout this neighborhood, by boundedness of the quadratic term. On its compact complement the risk stays below $L$, a contradiction. Take $\nu$ from a finite convex combination giving zero. Differentiating in each intercept and slope yields \eqref{eq:normal}.

\section{Exact risks when each report hides one sign pattern}\label{sec:signs}
Let $X$ be a finite set and $K=\Delta(X)$ the simplex of probability vectors on $X$. For a function $f$ on $X$ and $z\in\R^X$ write $\ip fz=\sum_xf(x)z(x)$, and write $fz$ for the vector $x\mapsto f(x)z(x)$. Fix a reference population $\mu\in\Delta(X)$ and functions $v_1,\dots,v_d:X\to\{-1,1\}$. We impose two conditions.
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(S1)] The signs are balanced and orthogonal under $\mu$, so $\ip{v_i}{\mu}=0$ for all $i$ and $\ip{v_iv_j}{\mu}=0$ for $i\ne j$.
\item[(S2)] For each $i$, the vectors $z\in\R^X$ with $\ip1z=0$ and $A_iz=0$ are exactly the multiples of $\mu v_i$.
\end{itemize}
By (S2), two populations have the same report on draw $i$ exactly when they differ by a multiple of $\mu v_i$. Report $i$ therefore determines $p$ up to the single number $\ip{v_i}{p}$, the mean of the sign $v_i$ in the population. Put $\beta_i=b(\mu v_i)$.

\begin{thm}[Orthogonal hidden signs]\label{thm:signs}
Under \textup{(S1)} and \textup{(S2)}, $w_i=2\abs{\beta_i}$ and
\[
 L=\sum_{i=1}^d\pi_i\beta_i^2,\qquad R=\max_i\pi_i\beta_i^2 .
\]
The affine rule $a_i(A_ip)=b(p)-\beta_i\ip{v_i}{p}$ attains $L$, and the rule \eqref{eq:rule} below attains $R$.
\end{thm}

The affine rule puts zero for the hidden sign mean. The value of $L$ follows from least squares for a prior on the extreme points, using only (S2) and balance. Orthogonality enters in the rule that attains $R$. If all the $v_i$ coincide, the two populations $\mu(1\pm v_1)$ have the same report on every draw and $R=L$.

The idea of the rule that attains $R$ is as follows. If a rule misses the hidden mean $\ip{v_i}{p}$ by $t_i$, its risk at $p$ is $\sum_i\pi_i\beta_i^2t_i^2$, and this is at most $\max_i\pi_i\beta_i^2$ as soon as $\sum_it_i^2\le1$. Putting zero for every hidden mean is not good enough, because at a point mass all $d$ means have magnitude one. We therefore look for functions $D_1,\dots,D_d$ on the simplex with two properties. Their squares add up to at most one, and $D_i$ grows at least as fast as the mean of $v_i$ along the segment of populations that report $i$ leaves open. If the rule picks the point of that segment where $\abs{D_i}$ is smallest, then $\abs{t_i}\le\abs{D_i(p)}$. On the four-type simplex of Section~\ref{sec:three} with uniform $\mu$ and $v_i$ positive on types $0,i$ and negative on $k,l$, $D_i=4(p_0p_i-p_kp_l)$ has both properties, and the rule is the product. In general square roots provide the first property, because $\sqrt p$ is a unit vector and $\sqrt\mu,v_1\sqrt\mu,\dots,v_d\sqrt\mu$ are orthonormal.

Accordingly, define the \emph{contrast} of a population $p$ with respect to $v_i$ by
\[
 D_i(p)=2\Bigl(\sum_x\sqrt{\mu(x)p(x)}\Bigr)\Bigl(\sum_xv_i(x)\sqrt{\mu(x)p(x)}\Bigr).
\]
On draw $i$ the populations with the same report as $p$ form a segment $F_i(p)=\{p+t\mu v_i:t\in\R\}\cap\Delta(X)$, which the report determines. By Lemma~\ref{lem:gain} below $D_i$ increases strictly along it. Let $\hat p_i$ be the point of $F_i(p)$ at which $\abs{D_i}$ is smallest, and report
\begin{equation}\label{eq:rule}
 a_i(A_ip)=b(\hat p_i).
\end{equation}

\begin{lem}[Contrast gain]\label{lem:gain}
Assume $\ip{v_i}{\mu}=0$. If $p$ and $p+t\mu v_i$ lie in $\Delta(X)$ and $t\ge0$, then $D_i(p+t\mu v_i)\ge D_i(p)+t$.
\end{lem}
\begin{proof}
Let $S_+(p)$ and $S_-(p)$ be the sums of $\sqrt{\mu(x)p(x)}$ over the points with $v_i(x)=1$ and $v_i(x)=-1$. Then $D_i=2(S_+^2-S_-^2)$. Put $p'=p+t\mu v_i$. Where $v_i=1$ we have $\sqrt{\mu p'}=\sqrt{\mu p+t\mu^2}$, the Euclidean length of the plane vector $(\sqrt{\mu p},\sqrt t\,\mu)$. The sum of the lengths is at least the length of the sum, and $\mu\{v_i=1\}=1/2$, so $S_+(p')^2\ge S_+(p)^2+t/4$. This is Minkowski's inequality for the exponent $1/2$, where it is reversed. Where $v_i=-1$ the same argument with $p$ and $p'$ exchanged gives $S_-(p)^2\ge S_-(p')^2+t/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signs}]
\emph{Widths.} Let $p,p'\in\Delta(X)$ have the same report on draw $i$, so $p-p'=t\mu v_i$ by (S2). Pairing with $v_i$ gives $t=\ip{v_i}{p}-\ip{v_i}{p'}$, hence $\abs t\le2$, with equality for $p=\mu(1+v_i)$ and $p'=\mu(1-v_i)$. These are populations because $\ip{v_i}{\mu}=0$. Since $b(p)-b(p')=t\beta_i$, we get $w_i=2\abs{\beta_i}$. Theorem~\ref{thm:chain} now gives $\max_i\pi_i\beta_i^2\le R\le L\le\sum_i\pi_i\beta_i^2$.

\emph{The affine rule.} The linear functional $z\mapsto b(z)-\beta_i\ip{v_i}{z}$ vanishes at $\mu v_i$, because $\ip{v_i}{\mu v_i}=1$. By (S2) it is a combination of the total mass and a linear functional of $A_iz$. On populations it is therefore an affine function of the report, and its error is $\beta_i\ip{v_i}{p}$, at most $\abs{\beta_i}$ in magnitude.

\emph{Lower bound for affine rules.} For an affine rule $a_i(y)=c_i+\ell_i(y)$ let $e_i(x)$ be the target minus the estimate at the point mass at $x$. The function $x\mapsto c_i+\ell_i(A_i\delta_x)$ pairs to zero with $\mu v_i$, by balance and because $A_i(\mu v_i)=0$. The function $x\mapsto b(\delta_x)$ pairs to $\beta_i$. Hence $\ip{e_i}{\mu v_i}=\beta_i$, and by the Cauchy--Schwarz inequality $\ip{e_i^2}{\mu}\ge\beta_i^2$. The average of the risks at the point masses, with weights $\mu$, is $\sum_i\pi_i\ip{e_i^2}{\mu}\ge\sum_i\pi_i\beta_i^2$.

\emph{The rule \eqref{eq:rule}.} Write $\hat p_i=p+\hat t_i\mu v_i$, so that the error on draw $i$ is $-\hat t_i\beta_i$. The contrast is continuous, and by Lemma~\ref{lem:gain} it increases along $F_i(p)$ by at least the length of the step. If it vanishes somewhere on $F_i(p)$, then $\hat p_i$ is that point and $\abs{\hat t_i}\le\abs{D_i(p)}$. If it has one sign on $F_i(p)$, then $\hat p_i$ is the endpoint in the direction of decreasing $\abs{D_i}$, and again $\abs{\hat t_i}\le\abs{D_i(p)}$. Now the vectors $\sqrt\mu$ and $v_i\sqrt\mu$, $i=1,\dots,d$, are orthonormal in $\R^X$ by (S1), and $\sqrt p$ is a unit vector. With $u=\sum_x\sqrt{\mu(x)p(x)}$, Bessel's inequality gives
\[
 \sum_i\hat t_i^{\,2}\ \le\ \sum_iD_i(p)^2=4u^2\sum_i\Bigl(\sum_xv_i(x)\sqrt{\mu(x)p(x)}\Bigr)^2\le4u^2(1-u^2)\le1 .
\]
The risk at $p$ is $\sum_i\pi_i\beta_i^2\hat t_i^{\,2}\le\max_i\pi_i\beta_i^2$.
\end{proof}

When $\mu$ is positive, the rule \eqref{eq:rule} has a variational description. Along $F_i(p)$ the derivative of $\sum_xp(x)^{3/2}\mu(x)^{-1/2}$ in $t$ is $\tfrac32\sum_xv_i(x)\sqrt{\mu(x)p(x)}$, which has the sign of $D_i$. So $\hat p_i$ is the population consistent with the report that minimizes $\sum_xp(x)^{3/2}\mu(x)^{-1/2}$. Up to an increasing affine change of scale this is the power divergence of $p$ from $\mu$ with index $1/2$ in the family of Cressie and Read \cite{cressie}, using the normalization in \cite[(9)]{tamcho}. Recovering a distribution from linear constraints by minimizing a divergence of this family is an existing method \cite{tamcho}. What is particular here is the index $1/2$, for which the rule is minimax.

The minimax rule need not be unique. On the four-type simplex the product rule selects the point with $p_0p_i=p_kp_l$. This is the independent coupling of the two agreement indicators, which maximizes entropy for their fixed margins. It can differ from \eqref{eq:rule}. At the independent coupling $(p_0,p_i,p_k,p_l)=(4,1,2,2)/9$, the sums of square roots on the two sides are $1$ and $2\sqrt2/3$, so the contrast is nonzero at an interior point of the segment.

There is also a useful bounded contrast. For $\varphi(u)=2u-\tfrac12u^2$ on $[0,2]$ and $\varphi(u)=2$ on $[2,\infty)$ take
\[
 \sum_{\mu(x)>0}\mu(x)v_i(x)\varphi(p(x)/\mu(x)).
\]
The squares of these contrasts sum to at most the variance of $\varphi(p/\mu)$ under $\mu$, hence at most one. Their derivatives along $\mu v_i$ are at least $\sum_{\mu(x)>0}(2\mu(x)-p(x))\ge1$. Thus the same selection argument works. Section~\ref{sec:poly} uses the quadratic part to construct polynomial rules.

\section{Overlapping tables of yes/no answers attain the factor}\label{sec:panels}
Let $r\ge3$ be odd and $N=2^{r-1}$. Each respondent answers $r$ yes/no questions, giving a pattern $x\in\Omega=\{-1,1\}^r$. A population is a probability vector $p$ on $\Omega$. For each question $j$, \emph{table $j$} is the joint distribution of the answers to the other $r-1$ questions. With probability $\pi_i$ table $i$ is lost and the remaining $r-1$ tables are reported. Here $\pi_i\ge0$ and $\sum_i\pi_i=1$. A table with $\pi_i=0$ is never lost, so the number $d$ of possible reports is the number of positive $\pi_i$, and Theorems~\ref{thm:chain} and~\ref{thm:signs} are applied to these draws. The target is
\[
 \theta(p)=p(1,\dots,1)+p(-1,\dots,-1),
\]
the share of respondents who answer every question alike. For $r=3$ this is the survey of Section~\ref{sec:three}. Let $\All$ be the class of all populations, $\Fair$ the class of populations in which every question is evenly split between yes and no, and $\Sym$ the class of populations that are unchanged when every respondent reverses all her answers. Then $\Sym\subset\Fair\subset\All$.

\begin{thm}[One lost table]\label{thm:panels}
For every class $K$, convex or not, with $\Sym\subseteq K\subseteq\All$, in particular for $\All$, $\Fair$ and $\Sym$,
\[
 L=N^{-2}=4^{1-r},\qquad R=N^{-2}\max_i\pi_i .
\]
Both infima are attained.
\end{thm}
\begin{proof}
For $S\subseteq[r]$ let $\chi_S(x)=\prod_{j\in S}x_j$, and for $z\in\R^\Omega$ let $\hat z(S)=\ip{\chi_S}{z}$, so that $z=2^{-r}\sum_S\hat z(S)\chi_S$.

\emph{What a lost table hides.} Table $j$ is a function on $\{-1,1\}^{[r]\setminus\{j\}}$, and its moments against $\chi_S$ are precisely the numbers $\hat z(S)$ with $j\notin S$. Hence the tables other than table $i$ determine $\hat z(S)$ for every $S$ that omits some $j\ne i$. The only other sets are $[r]\setminus\{i\}$ and $[r]$. Thus two vectors have the same report on draw $i$ exactly when they differ by
\begin{equation}\label{eq:kernel}
 \chi_{[r]\setminus\{i\}}(x)\,(\kappa+\lambda x_i),\qquad\kappa,\lambda\in\R .
\end{equation}

\emph{Reduction to $\Sym$.} For a population $p$ let $\bar p(x)=\tfrac12(p(x)+p(-x))$. Then $\bar p\in\Sym$, $\theta(\bar p)=\theta(p)$, and every table of $\bar p$ is the average of the corresponding table of $p$ and its reversal. A rule for $\Sym$ applied to the averaged tables therefore has the same risk at $p$ as at $\bar p$, and it is affine if the original rule is. So $L$ and $R$ are no larger for $\All$ than for $\Sym$. Both are monotone in the class, which gives equality for every $K$ in between.

\emph{$\Sym$ is a simplex with orthogonal hidden signs.} Let $X$ be the set of the $N$ antipodal pairs $\{x,-x\}$. A population in $\Sym$ is a probability vector on $X$, and $\Sym=\Delta(X)$. Functions on $X$ are the even functions on $\Omega$, and $\chi_S$ is even exactly when $\abs S$ is even. Take $\mu$ uniform on $X$ and $v_i=\chi_{[r]\setminus\{i\}}$, which is even since $r$ is odd. These signs are balanced, and $v_iv_j=\chi_{\{i,j\}}$ is balanced for $i\ne j$, so (S1) holds. Since $r$ is odd, $\chi_{[r]}$ is odd, and the even vectors of the form \eqref{eq:kernel} are the multiples of $v_i$. This is (S2). The target is the mass of the pair containing $(1,\dots,1)$, where every $v_i$ equals one, so $\beta_i=1/N$ for all $i$. Theorem~\ref{thm:signs} gives the two values and rules attaining them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:sharp}]
Take the simplex $\All$ in Theorem~\ref{thm:panels} and let only tables $1,\dots,d$ be at risk. The theorem gives the assertion for the share answering alike. For the other target put
\[
 C=\sum_{j=1}^d\pi_j^{-1/2},\qquad
 b(p)=\frac1C\sum_{i=1}^d\pi_i^{-1/2}\,\Pr_p\{v_i=1\}.
\]
This weighted mean of parity shares is linear in $p$ and invariant under reversal. On $\Sym$, balance and orthogonality give $\beta_i=1/(2C\sqrt{\pi_i})$. Thus Theorem~\ref{thm:signs} gives $L=d/(4C^2)$ and $R=1/(4C^2)$. Averaging the reported tables over reversal transfers these risks to $\All$ as above.
\end{proof}

For $d\ge2$ and equal probabilities every inequality in \eqref{eq:chain} other than $R\le L$ is then an equality. No construction based on Theorem~\ref{thm:signs} can use fewer than $d+1$ points, since $1,v_1,\dots,v_d$ are orthonormal under $\mu$. Three questions attain this minimum, with four antipodal pairs and $d=3$.

In terms of moments the two minimax rules read as follows. Since $\theta(p)=N^{-1}\sum_{\abs S\ \mathrm{even}}\hat p(S)$ and all these moments except $\hat p([r]\setminus\{i\})$ can be read from the tables that arrive, the best affine rule puts zero for the one hidden moment. The rule \eqref{eq:rule}, applied to the averaged tables, replaces it by its value at the reversal-symmetric population that fits the averaged tables and minimizes $\sum_xp(x)^{3/2}$. For three questions the product rule replaces the hidden moment $\hat p(\{k,l\})$ by $\hat p(\{i,k\})\,\hat p(\{i,l\})$.

The class $\Fair$ describes a survey in which every single question is known to be evenly split. By the theorem this knowledge reduces neither risk.

The parity of $r$ matters. For even $r$ the functions $\chi_{[r]\setminus\{i\}}$ and $\chi_{[r]}$ in \eqref{eq:kernel} exchange their roles on $\Sym$. Every draw hides the same direction $\chi_{[r]}$. The uniform distributions on the patterns with $\chi_{[r]}=1$ and with $\chi_{[r]}=-1$ share all tables of $r-1$ answers and have targets $2/N$ and $0$. Setting the hidden even moment to zero costs at most $1/N$ in absolute error. Hence $R=L=N^{-2}$ on every class between $\Sym$ and $\All$.

\section{Two tables per draw suffice for the full factor}\label{sec:hist}
In Theorem~\ref{thm:panels} each report consists of several overlapping tables. When every population is possible, reports that consist of a single table give no gain.

\begin{prop}[One table per draw]\label{prop:hist}
Let $K=\Delta(X)$ and suppose that draw $i$ reports the shares of the cells of one partition of $X$, which may depend on $i$. Then $L=R$ for every linear target and all $\pi$.
\end{prop}
\begin{proof}
Let $a$ be any rule. For a histogram $h$ on the cells of partition $i$ put $\bar a_i(h)=\sum_Ch(C)\,a_i(e_C)$, where $e_C$ is the histogram concentrated on the cell $C$. This rule is linear in the report. A point mass at $x$ reports $e_{C}$ for its cell, so at a population $p$ the error of $\bar a_i$ is the average, with weights $p(x)$, of the errors of $a_i$ at the point masses. By convexity of the square $\rho(\bar a,p)\le\sum_xp(x)\rho(a,\delta_x)\le\sup_K\rho(a,\cdot)$.
\end{proof}

This is the argument by which affine policies are optimal in two-stage robust optimization over a simplex \cite[Theorem~1]{bertsimas}, where the decision maker sees the whole uncertain vector. It applies whenever, for each draw, the distinct reports of the point masses are affinely independent. The overlapping tables of Theorem~\ref{thm:panels} violate this condition.

The proposition covers a joint table of any set of the answers in Section~\ref{sec:panels}, with one cell for each tuple of answers, provided every population is possible. On other convex classes the conclusion can fail. Write the three tables of Section~\ref{sec:intro} one after the other and divide by three. This gives a convex class of probability vectors on twelve cells. If the four cells of the lost table are merged into one, the nine cell shares say exactly what the other two tables say. The target \eqref{eq:theta} is linear on the twelve cells after replacing the constant by total mass. Each report can be converted affinely in either direction, so the uniform draw again gives ratio three.

With several tables per draw their joint distribution can be exactly what is missing. Two tables suffice for the full factor.

\begin{prop}[Two tables per draw]\label{prop:match}
For every $d\ge1$ there are a finite set $X$, a linear target and $d$ equally likely reports on $\Delta(X)$, each consisting of the cell shares of two partitions of $X$, with $L=dR>0$.
\end{prop}
\begin{proof}
Let $X=\{0,1\}^k$ with $M=2^k\ge\max(4,d+1)$ points, let $\mu$ be uniform, and let $v_1,\dots,v_d$ be distinct functions of the form $x\mapsto(-1)^{c\cdot x}$ with $c\in\{0,1\}^k$ nonzero, so that (S1) holds. For each $i$ list the points with $v_i=1$ as $x_1,\dots,x_{M/2}$ and those with $v_i=-1$ as $y_1,\dots,y_{M/2}$. Report $i$ gives the shares of the pairs $\{x_m,y_m\}$ and the shares of the pairs $\{y_m,x_{m+1}\}$, with indices modulo $M/2$. These are the two perfect matchings of a cycle along which $v_i$ alternates. A vector $z$ is invisible to both when $z(x_m)+z(y_m)=0=z(y_m)+z(x_{m+1})$ for all $m$, that is, when $z$ is a multiple of $v_i$. This is (S2). For the target $b(p)=p(x^*)$ at a fixed point $x^*$ we get $\abs{\beta_i}=1/M$, and Theorem~\ref{thm:signs} gives $L=M^{-2}$ and $R=M^{-2}/d$.
\end{proof}

\section{Classes symmetric about the origin}\label{sec:symmetric}
A survey law in $\Sym$ is fixed by reversal of all answers. A different symmetry is central in optimal recovery \cite{bakhvalov,packel,kriegkritzer}. It requires $K=-K$, after translating the center to zero if necessary. A translation only adds known constants to each report and to the target. Here we pass from a probability simplex to signed vectors by taking its convex hull with its negative.

Keep $X$, $\mu$, $v_i$ and $\beta_i$ from Section~\ref{sec:signs}, and suppose that every report determines the total mass $\ip1p$, as the entries of any table do. Let $B=\conv(\Delta(X)\cup-\Delta(X))$, the unit ball of the $\ell_1$ norm on $\R^X$, and extend the reports and the target linearly.

\begin{prop}[The symmetrized class]\label{prop:ball}
Let $d\ge2$ and assume \textup{(S1)}, \textup{(S2)} and that each report determines total mass on the signed space. On $B$
\[
 L=\sum_{i=1}^d\pi_i\beta_i^2,\qquad R=\max_{i\ne j}\bigl(\pi_i\beta_i^2+\pi_j\beta_j^2\bigr).
\]
So $R=L$ if $d=2$, and $L/R=d/2$ if the numbers $\pi_i\beta_i^2$ are equal and not zero.
\end{prop}
\begin{proof}
\emph{Affine rules.} If $p,p'\in B$ have the same report on draw $i$, then $p-p'$ has total zero, so $p-p'=t\mu v_i$ by (S2), and $\abs t=\norm{p-p'}\le2$. Hence $w_i\le2\abs{\beta_i}$, and Theorem~\ref{thm:chain} gives $L\le\sum_i\pi_i\beta_i^2$. Since $\Delta(X)\subset B$, Theorem~\ref{thm:signs} gives the reverse inequality.

\emph{Lower bound for all rules.} Let $i\ne j$ and take the uniform prior on the four points $\mu(sv_i+s'v_j)$ with $s,s'=\pm1$. By (S1) the signs $sv_i$ and $s'v_j$ agree on a set of $\mu$-measure $1/2$, so these points have $\ell_1$ norm one. On draw $i$ the report reveals $s'$ alone, since $A_i(\mu v_j)\ne0$ by (S2), and the target $s\beta_i+s'\beta_j$ is left with variance $\beta_i^2$. On draw $j$ it is left with variance $\beta_j^2$.

\emph{A rule.} Let $\varphi$ be the odd function on $\R$ with $\varphi(u)=\tfrac14u(6-u)$ for $0\le u\le3$ and $\varphi(u)=\tfrac94$ for $u\ge3$. It is continuously differentiable with $\varphi'(u)\ge\tfrac12(3-\abs u)$. Also $\varphi(u)^2\le2\abs u$, because $2u-\varphi(u)^2=\tfrac1{16}u(2-u)^2(8-u)$ for $0\le u\le3$ and $\varphi$ is constant for $u\ge3$. Put
\[
 E_i(p)=\sum_{\mu(x)>0}\mu(x)\,v_i(x)\,\varphi\bigl(p(x)/\mu(x)\bigr).
\]
The points of $B$ with the same report as $p$ on draw $i$ form a segment $\{p+t\mu v_i:t\in\R\}\cap B$. Measured by $t$ its length is at most two. Along it the derivative of $E_i$ is at least $\tfrac12\bigl(3-\norm{p+t\mu v_i}\bigr)\ge1$. Number the draws so that $c_i=\pi_i\beta_i^2$ is nonincreasing in $i$. On draw $i\ge2$ the rule reports the target at the point $p+t_i\mu v_i$ of the segment at which $\abs{E_i}$ is smallest. On draw $1$ it minimizes over the points within distance one of both ends, measured by $t$. If the segment has parameter interval $[a,b]$, this restricts it to $[\max(a,b-1),\min(b,a+1)]$, nonempty since $b-a\le2$. The error on draw $i$ is $-t_i\beta_i$. As in the proof of Theorem~\ref{thm:signs}, $\abs{t_i}\le\abs{E_i(p)}$ for $i\ge2$. Moreover $\abs{t_1}\le1$, because $p$ lies between the ends of its segment. We claim that
\begin{equation}\label{eq:two}
 \sum_{i=1}^dt_i^2\le2 .
\end{equation}
Then the risk at $p$ is $\sum_ic_it_i^2\le c_1t_1^2+c_2(2-t_1^2)\le c_1+c_2$, as asserted.

\emph{Proof of \eqref{eq:two}.} By (S1) the $v_i$ are orthonormal in $L^2(\mu)$. Bessel's inequality gives
\[
 \sum_iE_i(p)^2\ \le\ \sum_{\mu(x)>0}\mu(x)\,\varphi\bigl(p(x)/\mu(x)\bigr)^2\ \le\ 2\norm p\ \le\ 2 ,
\]
which proves \eqref{eq:two} if $\abs{t_1}\le\abs{E_1(p)}$. Otherwise, changing the sign of $v_1$ if necessary, let $e=t_1>0$. Then $E_1(p+e\mu v_1)\ge E_1(p)+e>0$. The admitted points form an interval, on which $E_1$ is continuous and increasing. If one of them lay below $p+e\mu v_1$, the points just below $p+e\mu v_1$ would also be admitted and have a smaller $\abs{E_1}$. So $p+e\mu v_1$ is the lowest admitted point. It lies above $p$, so it is not the lower end of the segment, and its distance from the upper end is exactly one. Thus $p+(1+e)\mu v_1\in B$.

Put $y=v_1p/\mu$ where $\mu>0$. Since $\varphi$ is odd, $\varphi(p/\mu)+ev_1=v_1(\varphi(y)+e)$. This function has the same inner products with $v_2,\dots,v_d$ in $L^2(\mu)$ as $\varphi(p/\mu)$, so Bessel's inequality shows that $\sum_{i\ge2}E_i(p)^2$ is at most the $\mu$-mean of $(\varphi(y)+e)^2$. We show below that for $0\le e\le1$ and all real $y$
\begin{equation}\label{eq:pointwise}
 (\varphi(y)+e)^2\ \le\ \frac{(2+2e+e^2)\abs y+(3e+2e^2)\abs{y+1+e}}{1+e}-3e-e^2 .
\end{equation}
The $\mu$-means of $\abs y$ and $\abs{y+1+e}$ are at most $\norm p\le1$ and $\norm{p+(1+e)\mu v_1}\le1$. Hence
\[
 \sum_{i\ge2}t_i^2\ \le\ \sum_{i\ge2}E_i(p)^2\ \le\ \frac{2+5e+3e^2}{1+e}-3e-e^2\ =\ 2-e^2 ,
\]
which is \eqref{eq:two}.

\emph{Proof of \eqref{eq:pointwise}.} Let $G$ be the right side minus the left side. If $y\ge0$, then $G=[2y-\varphi(y)^2]+e\,[3y-2\varphi(y)]\ge0$, since $\varphi(y)\le\frac32y$.

If $y=-u$ with $u\ge1+e$, then $G=[2u-\varphi(u)^2]+e\,[3u-6-4e+2\varphi(u)]$. For $u\ge2$ we have $\varphi(u)\ge2$, and both brackets are nonnegative. For $u=2-s$ with $0\le s\le1-e$,
\[
 G=\tfrac1{16}s^2(2-s)(6+s)+e\,\bigl[4(1-e-s)-\tfrac12s^2\bigr]\ \ge\ \tfrac1{16}s^2(4+4s-s^2)\ \ge\ 0,
\]
because $e\le1-s$.

If $y=-u$ with $0<u\le1+e$, then
\[
 \frac Gu=\frac{2-e-e^2}{1+e}+\frac{(6-u)\bigl(8e-u(6-u)\bigr)}{16} .
\]
Its derivative in $u$ is $-\frac1{16}\bigl(8e+3(2-u)(6-u)\bigr)\le0$. So $G/u$ is smallest at $u=1+e$, where $G\ge0$ by the previous case.
\end{proof}

The surveys with odd $r$ in Section~\ref{sec:panels} behave in the same way. Let at least two tables be at risk and $\Sym\subseteq K\subseteq\All$. Averaging over reversals, as in the proof of Theorem~\ref{thm:panels}, shows that on $\conv(K\cup-K)$ the affine risk is $N^{-2}$ and the unrestricted risk is $N^{-2}\max_{i\ne j}(\pi_i+\pi_j)$. For $d$ equally likely losses the ratio is $d$ on $K$ and $d/2$ on $\conv(K\cup-K)$.

Unbounded ratios on centrally symmetric convex classes are known for random samples of coordinates (Section~\ref{sec:related}). Here the ratio grows linearly in the number of possible reports. For coordinate readings under convex restrictions on squared coordinates alone, the ratio is at most $\pi/2$ \cite{means}. For two reports the ball $B$ has no gap, but a Euclidean ball in $\R^3$ can have one \cite[Theorem~1]{degree}. We next give an example in the plane with explicit risks and a universal upper bound.

\begin{prop}[No symmetric class attains the factor]\label{prop:away}
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(a)] Let $K=\{(s,t)\in\R^2:\abs{2s+t}\le6,\ \abs{s+2t}\le6\}$ and $b(s,t)=s+t$. The first draw shows $t$ and the second shows $s$, each with probability $1/2$. Then $L=9$ and $R=108-72\sqrt2$, so $L/R=(3+2\sqrt2)/4>1.457$.
\item[(b)] $L\le\bigl(\tfrac12+\tfrac{\sqrt2}3\bigr)dR$ for every $d\ge2$ and every compact convex class $K=-K$ with $d$ possible reports.
\end{itemize}
\end{prop}
\begin{proof}
\emph{(a)} The rule that puts $-\frac12$ times the visible number for the hidden one has error at most $3$, so $L\le9$. Under the prior with mass $\frac38$ at each of $\pm(2,2)$ and $\frac18$ at each of $\pm(6,-6)$ the mean of $(s-\gamma t-c)^2$ is $3(1-\gamma)^2+9(1+\gamma)^2+c^2\ge9$ for all $\gamma$ and $c$, and so is that of $(t-\gamma s-c)^2$. Hence $L=9$.

For arbitrary rules take the prior with mass $m_0=(\sqrt2-1)/2$ at each of $\pm(2,2)$ and $m_1=(2-\sqrt2)/4$ at each of $\pm(-4,2)$ and $\pm(2,-4)$. These points lie in $K$. If the first draw shows $t=\pm2$, two values of $s$ at distance $6$ are possible, with probabilities in the ratio $m_0:m_1$. If it shows $t=\pm4$, then $s$ is determined. So the mean variance of $s$ given $t$ is $2\cdot36\,m_0m_1/(m_0+m_1)=108-72\sqrt2$. The second draw is the same with $s$ and $t$ exchanged. Hence $R\ge108-72\sqrt2$.

This risk is attained. Let $f$ be the odd function that is affine on $[0,2]$, $[2,4]$ and $[4,6]$ with $f(0)=0$, $f(2)=8-6\sqrt2$, $f(4)=-2$ and $f(6)=-6$, and put $f$ of the visible number for the hidden one. The risk at $(s,t)$ is $\frac12(s-f(t))^2+\frac12(t-f(s))^2$. It is convex on each piece into which the lines $s=\pm2$, $s=\pm4$, $t=\pm2$ and $t=\pm4$ cut $K$, so its maximum is attained at a vertex of a piece. Up to exchanging $s$ and $t$ and changing both signs, the vertices are $(2,2)$, $(4,-2)$, $(2,-2)$, $(4,-4)$, $(5,-4)$ and $(6,-6)$. The risk is $108-72\sqrt2\approx6.18$ at the first two and at most $4.5$ at the others.

\emph{(b) Two residuals.}
Averaging an affine rule with $y\mapsto-a_i(-y)$ cannot raise the worst risk. Hence we may take a linear minimax rule $\ell$. Use the finite prior $\nu$ of \eqref{eq:normal}. Write $\eta_i^2=\mathbb E_\nu e_i^2$ and $\Lambda_i=\pi_i\eta_i^2$, so $\sum_i\Lambda_i=L$. We will show for every pair that
\begin{equation}\label{eq:pair}
 \Lambda_i+\Lambda_j\le (1+2\sqrt2/3)R .
\end{equation}
Summing over unordered pairs gives the result.

For $\eta_i>0$ put $\varepsilon_i=e_i/\eta_i$ and $u_i=\mathbb E_\nu[\varepsilon_i(p)p]$. Then $A_i u_i=0$ by \eqref{eq:normal}, and $b(u_i)=\eta_i$ by linearity and the same identity. For any function $g$ on the support of $\nu$,
\[
 \mathbb E_\nu[g(p)p]\in K\quad\text{if}\quad \mathbb E_\nu|g|\le1,
\]
by convexity and symmetry. Thus $\pm u_i/\mathbb E_\nu|\varepsilon_i|$ belong to $K$ and are indistinguishable on draw $i$. This gives
$\Lambda_i\le R(\mathbb E_\nu|\varepsilon_i|)^2\le R$.
It proves \eqref{eq:pair} if either term vanishes.

Take two positive terms, numbered $1,2$. All expectations below are under $\nu$. Put
\[
 M=\mathbb E\max(|\varepsilon_1|,|\varepsilon_2|),\qquad
 S=\mathbb E|\varepsilon_1+\varepsilon_2|,\qquad
 T=\mathbb E|\varepsilon_1-\varepsilon_2|.
\]
By changing the signs of $\varepsilon_2$ and $u_2$ together if needed, arrange $S\ge T$. Since $S+T=2M$, we have $x=M/S\in[1/2,1]$.

\emph{A common prior for both draws.}
The six coefficient pairs
\[
 (s,t)=\pm(x,x),\quad\pm(x-2,x),\quad\pm(x,x-2)
\]
give points $(su_1+tu_2)/M$ in $K$. Indeed the first pair of signs costs $xS=M$ in expected absolute value. For the next two points,
\[
 \mathbb E|(x-2)\varepsilon_1+x\varepsilon_2|
 \le 2(1-x)\mathbb E|\varepsilon_1|+xT
 \le 2(1-x)M+xT=M ,
\]
and the other two follow by exchange. Give each of the first two labels mass $m_0$ and each remaining label mass $m_1$, as in (a). On draw $1$ the report depends only on $t$. Give the estimator extra information. Group the labels $(x,x),(x-2,x)$ together, their negatives together, and the other labels separately. Each group fixes $t$. Even with the group known, the mean conditional variance of $s$ is
\[
 2\cdot 4\,m_0 m_1/(m_0+m_1)=12-8\sqrt2 .
\]
This calculation uses labels, so it remains valid if points coincide at $x=1$ or the vectors $u_i$ are dependent. On draw $2$ exchange $s$ and $t$. Since $b(u_i)^2=\eta_i^2$, the two draws alone give
\[
 R\ge (12-8\sqrt2)(\Lambda_1+\Lambda_2)/M^2 .
\]
This proves \eqref{eq:pair} when $M^2\le4/3$.

\emph{When the magnitudes differ.}
For $M^2\ge4/3$ the individual bounds suffice. The Gram matrix of $|\varepsilon_1|,|\varepsilon_2|$ has diagonal entries one and off-diagonal entries $\mathbb E|\varepsilon_1\varepsilon_2|$. Taking their inner products with the unit constant function therefore gives
\[
 \frac{\Lambda_1+\Lambda_2}{R}
 \le \sum_{i=1}^2(\mathbb E|\varepsilon_i|)^2
 \le 1+\mathbb E|\varepsilon_1\varepsilon_2|.
\]
Indeed the last bound is the largest eigenvalue of the Gram matrix. The larger and smaller magnitudes have second moments $z$ and $2-z$, respectively, with $z\ge M^2\ge4/3$. By Cauchy--Schwarz,
$\mathbb E|\varepsilon_1\varepsilon_2|\le\sqrt{z(2-z)}\le2\sqrt2/3$,
proving \eqref{eq:pair}.
\end{proof}

\paragraph{A larger ratio for two reports.}
Keep the two draws and the target of Proposition~\ref{prop:away}(a), and let $K$ be the square with vertices $\pm(5,-2)$ and $\pm(2,5)$. Under the uniform law on the vertices the coordinates have mean zero and variance $29/2$ and are uncorrelated. So every affine rule has mean risk at least $29/2$ there, and putting zero for the hidden number gives $L=29/2$. For a nonlinear rule let $f$ be the odd function that is linear between consecutive integers and has the values $(0,-75,-134,-137,-57,360)/180$ at $0,1,\ldots,5$. Put $f(t)$ for a hidden $s$ and $-f(s)$ for a hidden $t$. The risk is convex on each piece into which the lines with integer $s$ or integer $t$ cut $K$, so it is largest at one of the $93$ vertices of these pieces. The largest value is $28759457/3175200<9.06$. Hence $R<9.06$ and $L/R>8/5$. We do not know $R$ for this square.

For $d>2$, split a probability $0<\varepsilon<1$ among $d-2$ further draws, each of positive probability and each revealing the whole vector. Multiply the two original probabilities by $1-\varepsilon$. On the new draws even an affine rule recovers the target exactly. On the original draws the estimation problem is unchanged. Thus both $L$ and $R$ are multiplied by $1-\varepsilon$ and their ratio stays the same.

\section{A fixed number of respondents helps only nonlinear rules}\label{sec:finite}
Keep the survey of Section~\ref{sec:panels} and suppose it is known that the tables come from exactly $q$ respondents, $q$ even, with every question evenly split. Let $K_q$ be the set of populations $p\in\Fair$ for which every $q\,p(x)$ is an integer, and let $L_q$ and $R_q$ be the two minimax risks over $K_q$. The class $K_q$ is finite and not convex.

\begin{prop}[Fixed size]\label{prop:finite}
Let $r\ge3$ be odd, $N=2^{r-1}$ and $q\ge2$ even.
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(a)] $L_q=N^{-2}$.
\item[(b)] If $q<N$, every report determines the population, and $R_q=0$.
\item[(c)] If $q\ge N$, then $\bigl(N\lfloor q/N\rfloor/q\bigr)^2N^{-2}\max_i\pi_i\le R_q\le N^{-2}\max_i\pi_i$.
\item[(d)] $R_q=N^{-2}\max_i\pi_i$ if and only if $N$ divides $q$.
\item[(e)] For three questions and any lottery,
\[
 q^2R_q=\lfloor q/4\rfloor^2\max_i\pi_i\qquad(q\notin\{6,10\}).
\]
For $q\equiv2\bmod 4$ with $q\ge14$, one integer estimate of the count attains this value for every lottery. The values at $q=6$ and $q=10$ are given after the proof of parts (a)--(d).
\end{itemize}
\end{prop}

For $q=2$ the class consists of the $N$ populations of two respondents with opposite answers. Some rule then makes no error, while the best affine rule is no better than on all of $\Fair$. So the bound $L\le dR$ fails without convexity, even with a larger constant in place of $d$.

Part (b) is an instance of the minimum volume bound for trades. If two distinct multisets of binary records have the same counts on every set of $t$ questions, the difference of their counts is a nonzero null $t$-design. It has at least $2^{t+1}$ nonzero entries by Frankl and Pach \cite[Theorem~1]{franklpach}. After cancellation each side therefore has at least $2^t$ records, since the two totals agree. Ghorbani et al.\ \cite[Lemma~4]{trades} give the bound in terms of trades and also credit Hwang. Apply this bound with $t=r-2$ within each group of $q/2$ respondents giving a fixed answer to question $i$. Nunley \cite[Theorem~14]{nunley} uses the same fact for populations of voters. The short proof below also gives the bounds \eqref{eq:count}, which part (d) needs.

\begin{proof}[Proof of parts (a)--(d)]
(a) Since $K_q\subset\Fair$, Theorem~\ref{thm:panels} gives $L_q\le N^{-2}$. The $N$ populations that put mass $1/2$ on a pattern and $1/2$ on its reversal lie in $K_q$. They are the point masses of the simplex $\Sym=\Delta(X)$, and the lower bound for affine rules in the proof of Theorem~\ref{thm:signs} uses only the risks at the point masses.

(b) Let two members of $K_q$ have the same report on draw $i$, and let $g$ be the difference of their full counts, $q(p-p')$. By \eqref{eq:kernel}, $g(x)=\chi_{[r]\setminus\{i\}}(x)(\kappa+\lambda x_i)$. On the $N$ patterns with $x_i=1$ the integer $g(x)$ equals $\kappa+\lambda$ at half of the patterns and $-(\kappa+\lambda)$ at the other half. So the first population has at least $\abs{\kappa+\lambda}$ respondents at each of $N/2$ patterns with $x_i=1$. It has exactly $q/2$ respondents with $x_i=1$. The same holds for $x_i=-1$ and $\kappa-\lambda$. Hence
\begin{equation}\label{eq:count}
 \kappa+\lambda\ \text{and}\ \kappa-\lambda\ \text{are integers},\qquad\abs{\kappa+\lambda}\le q/N,\qquad\abs{\kappa-\lambda}\le q/N .
\end{equation}
For $q<N$ both vanish, so $g=0$ and the report determines the table of counts. This uses the even split. Without it the two respondents $(1,1,1)$, $(1,-1,-1)$ and the two respondents $(1,1,-1)$, $(1,-1,1)$ give the same report when the table for questions $2$ and $3$ is lost, although the targets are $1/2$ and $0$.

(c) The upper bound holds because $K_q\subset\Fair$. For the lower bound let $\pi_i$ be largest and $h=\lfloor q/N\rfloor$. Put $h$ respondents on every pattern with $\chi_{[r]\setminus\{i\}}=1$, or instead on every pattern with $\chi_{[r]\setminus\{i\}}=-1$, and in both cases add the same $q-hN$ respondents in pairs with opposite answers. Both populations lie in $K_q$. They have the same report on draw $i$ by \eqref{eq:kernel}, and their targets differ by $2h/q$, since both constant patterns have $\chi_{[r]\setminus\{i\}}=1$. The two-point argument of Theorem~\ref{thm:chain} gives $R_q\ge\pi_ih^2/q^2$.

(d) If $N$ divides $q$ the bounds in (c) agree. Let $N$ not divide $q$, and let $a^*$ be the rule \eqref{eq:rule} applied to the averaged tables, with risk at most $\rho_0=N^{-2}\max_i\pi_i$ everywhere. We determine where it has risk exactly $\rho_0$. In the proof of Theorem~\ref{thm:signs} this requires $\sum_i\hat t_i^{\,2}=1$, $\abs{\hat t_i}=\abs{D_i(\bar p)}$ for all $i$, and $\hat t_i=0$ unless $\pi_i$ is largest. Take $i$ with $\hat t_i\ne0$. Then $D_i$ vanishes at $\hat p_i$, since otherwise Lemma~\ref{lem:gain} would give $\abs{\hat t_i}<\abs{D_i(\bar p)}$, and the lemma holds with equality between $\hat p_i$ and $\bar p$. Equality in the triangle inequality, with $\mu$ uniform, forces $\bar p$ to be constant on each of the sets $\{v_i=1\}$ and $\{v_i=-1\}$, so $\bar p=\mu(1+cv_i)$. By (S1) the contrasts $D_j(\bar p)$ with $j\ne i$ vanish and $D_i(\bar p)=c$. Since the squares of the $\hat t_j$ add up to one, $c=\varepsilon$ with $\varepsilon=\pm1$. At such a population $a^*$ errs only on draw $i$, where it reports $1/N$ and the target is $(1+\varepsilon)/N$.

Let $E$ be the set of populations in $K_q$ where the risk equals $\rho_0$. If $E$ is empty the upper bound is already strict by finiteness. Suppose $p,p'\in E$ have the same report on a draw $i$ on which $a^*$ errs at $p$. Then $\bar p-\bar p'$ is a multiple of $\mu v_i$, so by orthogonality $\bar p'$ must use the same sign pattern, $\bar p'=\mu(1+\varepsilon'v_i)$ with $\varepsilon'=\pm1$. If $\varepsilon'\ne\varepsilon$, the targets would differ by $2q/N$ in counts. But by \eqref{eq:kernel} that difference is $(\kappa+\lambda)+(\kappa-\lambda)$, a sum of two integers which by \eqref{eq:count} is at most $2\lfloor q/N\rfloor<2q/N$ in magnitude. So $\varepsilon'=\varepsilon$. We may therefore move the estimate of $a^*$ at every such report by a small fraction $\eta$ of the way toward the common target. Every member of $E$ seeing a changed report has that same target. This lowers the risk at each member of $E$. For small $\eta$ it keeps the risk below $\rho_0$ at the finitely many other members of $K_q$. Hence $R_q<\rho_0$.
\end{proof}

\paragraph{Three questions at every population size.}
The lower bound in Proposition~\ref{prop:finite}(c) usually gives the exact answer in this survey. Two sizes are exceptional. Here are the precise formulas for part~(e), proved in Appendix~\ref{app:fixed}. Write $\omega_i=\sqrt{\pi_i}$, allowing zeros, and $t=2q\sqrt{R_q}$. Use $u_+=\max(u,0)$.

\begin{itemize}\setlength{\itemsep}{2pt}
\item At $q=6$, $t$ is the unique nonnegative root of
\[
 \sum_{i=1}^3(4\omega_i-t)_+^2=t^2 .
\]
\item At $q=10$, $t$ is the least number at least $4\max_i\omega_i$ for which six numbers $s_{ij}\in[0,4\omega_j]$, $i\ne j$, satisfy
\begin{equation}\label{eq:ten}
 \begin{aligned}
 (8\omega_i-t)_+^2+\sum_{j\ne i}s_{ij}^2&\le t^2 &&(1\le i\le3),\\
 (4\omega_j-s_{ij})^2+(4\omega_i-s_{ji})^2&\le t^2 &&(i<j).
 \end{aligned}
\end{equation}
\end{itemize}

For $d=2$ or $3$ equally likely losses, put $k=\sqrt d\,t$. At $q=6$ this gives $k=4\sqrt d/(1+\sqrt d)$. At $q=10$ it gives the unique $k\in[4,3\sqrt2]$ satisfying
\[
 (8-k)^2+(d-1)(4-k/\sqrt2)^2=k^2 .
\]
Indeed, averaging feasible arrays in \eqref{eq:ten} over permutations of the active draws preserves feasibility. For distinct active $i,j$, their common $\sqrt d\,s_{ij}$ must be at least $4-k/\sqrt2$. Taking this value and zero for the entries involving inactive draws suffices as soon as the left side above is at most $k^2$. The left side decreases and the right side increases, with opposite order at the endpoints.

Table~\ref{tab:finite} shows the effect of fixing the population size. With three tables at risk the ratio $L_q/R_q$ is about $4.20$, $4.37$ and $4.08$ at $q=6$, $10$ and $14$. These exceed the number of reports, which Theorem~\ref{thm:chain} excludes for convex classes.

For $q=14$ the rule of Appendix~\ref{app:fixed} has a short description in counts. The agreement count in each table is even by the equal margins. Given reported agreement counts $2a\le 2b$, estimate the number answering alike by the nearest integer to $2ab/7$, except at $(a,b)=(1,3),(1,4),(3,6),(4,6)$ where we use $0,2,6,6$, respectively. The sum of the three squared count errors is at most $9$, giving $14^2R_{14}=9\max_i\pi_i$ for every lottery.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$q$ & $2$ & $4$ & $6$ & $8$ & $10$ & $12$ & $14$ & $16$\\
\midrule
Three tables at risk, $\pi_i=1/3$ & $0$ & $1$ & $0.7145$ & $1$ & $0.6866$ & $1$ & $0.7347$ & $1$\\
Two tables at risk, $\pi_i=1/2$ & $0$ & $1$ & $0.6100$ & $1$ & $0.6652$ & $1$ & $0.7347$ & $1$\\
\bottomrule
\end{tabular}
\caption{The ratio of $R_q$ to its value $\max_i\pi_i/16$ on $\Fair$, for $r=3$ and $q$ respondents. The entries at $q=6,10$ are $k^2/(q/2)^2$ with $k$ as above. At $q=14$ both values are $36/49$. We round these three columns to four decimal places.}\label{tab:finite}
\end{table}

\section{Polynomial rules can attain the optimum}\label{sec:poly}

The product rule for three questions has degree two. For longer surveys the square roots in \eqref{eq:rule} suggest that exact optimality might require a nonpolynomial rule. In fact polynomials suffice, although no fixed degree works for all surveys. The degree of a polynomial rule is the largest total degree in the reported entries on any draw.

\begin{thm}[Polynomial estimation]\label{thm:poly}
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(a)] In the setting of Theorem~\ref{thm:chain}, let $n\ge1$ be an integer. Every polynomial rule of degree at most $n$ and worst risk $T$ satisfies
\[
 L\le n^2\cot^2\!\bigl(\pi/(4n)\bigr)\,T .
\]
For $K=-K$ the multiplier can be replaced by the square of the largest odd integer at most $n$.
\item[(b)] In the setting of Theorem~\ref{thm:signs} there is a polynomial rule attaining $R$ for all choices of the probabilities simultaneously. The same holds for Theorem~\ref{thm:panels}. With $d$ equally likely losses in that survey, the degree $n$ of any minimax polynomial rule satisfies $n^2\cot^2(\pi/(4n))\ge d$, and therefore $n>(\sqrt{\pi}/2)d^{1/4}$.
\end{itemize}
\end{thm}

\begin{proof}
\emph{(a) A polynomial on a segment.}
Suppose $L>0$, take the rule $\ell$, residuals $e_i$ and prior $\nu$ of \eqref{eq:normal}, and let $a$ be the polynomial rule. Fix $p_0\in K$, write $p_t=(1-t)p_0+tp$ and set
\[
 P(t)=L^{-1}\sum_i\pi_i\mathbb E_\nu
 \left[e_i(p)\bigl(b(p_t)-a_i(A_ip_t)\bigr)\right].
\]
On $[0,1]$ this polynomial of degree at most $n$ satisfies $|P|\le\sqrt{T/L}$ by Cauchy--Schwarz. Moreover $P(0)=0$ and $P'(0)=1$. Indeed, the constant and the first derivative at zero of $a_i(A_ip_t)$ are affine functions of $A_ip$, so both are orthogonal to $e_i$. The target contributes $\mathbb E_\nu[e_i(p)b(p)]=\mathbb E_\nu e_i^2$ to the derivative before weighting.

Schur \cite[p.~279 and Theorem~III]{schur} proved that every polynomial $f$ of degree at most $n$ with $f(0)=0$ satisfies $\abs{f'(0)}\le n\cot(\pi/(4n))\sup_{[0,1]}\abs f$. This gives the assertion. We include a short proof by Chebyshev alternation, writing $T_n(\cos s)=\cos(ns)$. With $c=\cos(\pi/(2n))$ the polynomial $Q(t)=T_n((1+c)t-c)$ vanishes at zero, has $|Q'(0)|=n\cot(\pi/(4n))$, and takes alternating values $\pm1$ at $n$ points in $(0,1]$. If $\sup_{[0,1]}|P|<1/|Q'(0)|$, the difference $P-Q/Q'(0)$ has a double zero at zero and at least $n-1$ intervening zeros, an impossibility.

For $K=-K$ take $p_0=0$. Now $|P|\le\sqrt{T/L}$ on $[-1,1]$, also for the odd part of $P$. The degree of the odd part is at most the largest odd integer $m\le n$, and its derivative at zero is one. Bernstein's inequality at the origin gives $1\le m\sqrt{T/L}$. This bound is also contained in \cite[Theorem~V]{schur}.

\emph{(b) Where approximation must be exact.}
First suppose $\mu>0$. Write $E$ for expectation under $\mu$, $u=p/\mu$, $m_i=E[v_i u]$ and $q_i=u-m_iv_i$. By (S2) $q_i$ is affine in the report. It suffices to estimate $m_i$ by polynomials in $q_i$ with sum of squared errors at most one, since the affine rule of Theorem~\ref{thm:signs} then needs only the estimated means multiplied by $\beta_i$ added back.

Put $\psi(t)=2t-t^2/2$ and $\varphi(t)=\psi(\min(t,2))$ for $t\ge0$. For fixed $q_i$ choose $M_i=M_i(q_i)$ minimizing
\[
 \big|E[v_i\varphi(q_i+s v_i)]\big|\qquad
 \text{over }s\text{ with }q_i+s v_i\ge0 .
\]
Before taking absolute values the derivative is $E[(2-q_i-sv_i)_+]\ge1$. Thus the minimizer is unique and continuous in $q_i$, since the endpoints $\max_{v_i=1}(-q_i)$ and $\min_{v_i=-1}q_i$ are continuous. As in Theorem~\ref{thm:signs}, the errors $F_i=m_i-M_i$ satisfy
\[
 |F_i|\le|E[v_i\varphi(u)]|,\qquad
 \sum_i F_i^2\le\operatorname{Var}_\mu(\varphi(u))\le1.
\]
Equality in the sum requires $\varphi(u)$ to take values $0,2$ with equal mass, so $Eu=1$ forces $u$ itself to take just these values. Some $F_k$ is nonzero. A nonzero feasible move along $v_k$ requires $v_k$ constant on the zero set, which has mass $1/2$. By balance, $u=1+\sigma v_k$ for a sign $\sigma$.

\emph{A quadratic approximation at the equality points.}
The quadratic estimate $H_i=\tfrac12 E[v_i(q_i-1)^2]$ has error
\[
 \Delta_i=m_i-H_i=E[v_i\psi(u)]
\]
by expansion using $Eu=1$. Near $q_i=1$ we have $M_i=H_i$, since $q_i+H_i v_i$ lies strictly between $0$ and $2$ and has zero contrast. At $u=1+\sigma v_k$ this deals with $i=k$. For $i\ne k$ both errors vanish by orthogonality, so again $M_i=H_i$.

Define the nonnegative polynomial weight
\[
 W_i=E[(q_i-1)^2]
 \prod_{j\ne i}\ \prod_{\tau=\pm1}
 E[(q_i-1-\tau v_j)^2].
\]
It vanishes only at $q_i=1$ or $q_i=1+\tau v_j$ with $j\ne i$, where $M_i=H_i$.
For $\lambda>0$ take a polynomial $P_i$ within $\lambda$ of $(M_i-H_i)/(W_i+\lambda)$ uniformly on the compact set of possible $q_i$, by Stone--Weierstrass. Use the polynomial estimate $H_i+W_iP_i$. Its error $G_i$ satisfies
\[
 \left|G_i-\frac{\lambda\Delta_i+W_i F_i}{W_i+\lambda}\right|\le\lambda W_i .
\]
Thus $G_i\to F_i$ uniformly as $\lambda\downarrow0$. Indeed $|M_i-H_i|$ is uniformly small for small $W_i$, and away from zero $\lambda/(W_i+\lambda)$ is uniformly small. It remains to control the sum of squares near each possible equality point.

\emph{Local slack.}
Fix $u_*=1+\sigma v_k$. Near $u_*$ we have $F_k=\Delta_k$ and $u\le2$ wherever $u_*=0$. Put $D=1-\sigma\Delta_k$. Then
\[
 D=E\bigl[|\psi(u)-u_*|\bigr]\ \ge\ \tfrac12 E[(u-u_*)^2].
\]
Indeed, where $u_*=2$ the deficit is $2-\psi(u)=(u-2)^2/2$. Where $u_*=0$ it is $\psi(u)\ge u^2/2$. Replacing $\psi$ by $\varphi$ only decreases the absolute difference. For $i\ne k$ we have $E[v_i u_*]=0$, so both $|\Delta_i|$ and $|F_i|$ are at most $D$.

Each $W_i$ is bounded by a constant times $E[(u-u_*)^2]$. One factor is the squared distance after orthogonal projection off $v_i$, and the other factors are bounded. Choose $\lambda$ small enough that $\lambda W_i\le D/2$ for every $i$. Shrink the neighborhood so that $8dD\le1$. Then $|G_k|\le1-D/2$ and $|G_i|\le2D$ for $i\ne k$, whence
\[
 \sum_iG_i^2\le 1-D/2+4dD^2\le1 .
\]
There are finitely many equality points, and on the compact complement of their neighborhoods uniform convergence suffices.

\emph{Reduction to positive reference weights.}
If $S=\operatorname{supp}\mu$ is a proper subset of $X$, every report determines $p$ off $S$ affinely by (S2). Redistribute this known mass $e$ on $S$ as $e\mu$. For the new population on $S$, each $q_i$ is still affine in report $i$, since a shift along $\mu v_i$ leaves it unchanged. The original target differs from the new one by the known linear correction $b(p1_{X\setminus S}-e\mu)$.

For the survey, apply the polynomial rule for $\Sym$ to the reported tables averaged with their reversals. This linear preprocessing preserves the degree bound and works on all of $\All$. For the lower bound restrict any minimax rule to $\Sym$, where $L=dR>0$ for equiprobable losses. Draw-specific constants have average risk at least $1/4$ on two laws in $\Sym$ with targets $0$ and $1$, whereas $R\le 1/16$. Thus the degree $n$ is positive. Part (a) gives $d\le n^2\cot^2(\pi/(4n))$, and $\cot t<1/t$ for $0<t<\pi/2$ gives $d<16n^4/\pi^2$, as required.
\end{proof}

\section{Related work}\label{sec:related}
\paragraph{One report.}
For exact linear information on a convex class symmetric about the origin, Bakhvalov \cite[pp.~246--247]{bakhvalov} proves Smolyak's lemma. Novak and Wo\'zniakowski \cite[Theorem~4.7 and the remark after its proof]{nw} give a textbook account and credit the extension to general convex classes to Sukharev \cite{sukharev}. See also \cite[arXiv version, p.~2]{foucart}. Lemma~\ref{lem:affine} gives a proof of the extension. Applying it separately to each report yields $L\le dR$.

The scalar target matters. With several target components, linear recovery from one fixed report can be suboptimal \cite[Table~1]{packel}. Krieg and Kritzer \cite[arXiv version, p.~2]{kriegkritzer} describe an example due to Kashin, Garnaev and Gluskin. For the identity on the unit ball of $\ell_1^m$, with $\ell_2$ loss and $m/2$ linear measurements, the ratio of optimal squared errors is of order $m$. In that problem each method can choose its measurements.

For a scalar target, strict suboptimality under a randomly selected report was already known. For numbers in a box Chen, Valiant and Valiant report a numerical factor of $1.004$ \cite[Fact~1 and Example~4]{cvv}, and Hull proves a strict gap for bounded potential outcomes \cite[Corollary~1]{hull}. On other symmetric convex classes the loss is unbounded, as described below for random samples of coordinates. The distinguishing feature of Theorem~\ref{cor:sharp} is exact attainment of the full factor for every prescribed positive lottery. Theorem~\ref{thm:signs} identifies the unrestricted risk and a simultaneous minimax rule. In the survey with three questions even the familiar product estimate is minimax.

\paragraph{Noise in place of a random report.}
In Gaussian white noise, Ibragimov and Khas'minskii \cite{ik} proved a constant-factor comparison for a linear functional on a convex class symmetric about the origin. For general convex classes Cai and Low \cite[arXiv version, p.~2]{cailow} attribute the factor $1.25$ to Donoho and Liu \cite{donoholiu}. See also Corollary~1 of Donoho's technical report \cite{donoho}. The numerical constant comes from a bounded normal mean \cite{dlm}. The comparison can fail for nonconvex classes \cite[arXiv version, pp.~2--3]{cailow} or for a whole vector even on a symmetric convex class \cite[p.~1429]{dlm}. Here every observed entry is exact.

\paragraph{Random samples of coordinates.}
Chen, Valiant and Valiant \cite{cvv} sample coordinates in a box and allow the weights of a linear estimate to depend on the sample and target indices. Brown-Cohen \cite[Theorems~2.3, 2.4 and~4.2]{browncohen} gives algorithms for boxes and Euclidean balls and a combinatorial condition on the sampling design that gives a constant lower bound on the risk of every rule on a box. For classes $\{x:(x_j^2)_j\in D\}$ with $D$ compact and convex in the nonnegative orthant, the sharp universal factor is $\pi/2$, with upper bounds $\pi^2/8$ and $4/3$ for two and three possible draws \cite[Theorems~1 and~2, Corollary~10]{means}. These classes are orthosymmetric and quadratically convex in the terminology of \cite[p.~1423]{dlm}. Exact tables can be adjoined as extra coordinates, but their nonnegativity and consistency relations generally destroy sign symmetry. The designs showing that $\pi/2$ is sharp also leave one of $d$ orthogonal sign effects almost unseen on each of $d$ equally likely draws \cite[Section~4]{means}. In a box the squares of these effects sum to at most one, so a linear rule that ignores the hidden effect has mean squared error at most $1/d$. On a simplex all the hidden means can have magnitude one at the same population.

On other symmetric convex classes the ratio can be arbitrarily large. Let $m^{-1}\sum_j\abs{x_j}^\alpha\le1$ in $\R^m$ with $1<\alpha<2$, and estimate the mean of the coordinates from $n$ independent uniform readings. Averaging the readings after replacing those above $n^{1/\alpha}$ in magnitude by zero gives a root mean squared error of order $n^{1/\alpha-1}$. Heinrich and Novak \cite[arXiv version, pp.~6--7]{heinrichnovak} describe this rule. For $m>\beta n$ with $\beta>1$ fixed, Math\'e's bound \cite[Theorem~3]{mathe}, rescaled from the sum on the unit $\ell_\alpha$ ball to the mean on this class, gives root mean squared error of order $\min(m^{1/\alpha-1/2}n^{-1/2},1)$ for the best linear method, even if it may choose its lottery. For $m\ge n^{\alpha/(2-\alpha)}$ this does not decrease with $n$. An elementary example of this kind is in \cite[Appendix~E, Other knowledge]{means}.

On a Euclidean ball in $\R^3$ centered at the origin, a fair coin reveals $x$ or $y$. As $\gamma$ varies in the target $x+y+\gamma z$, every odd degree at least five, and no other finite degree, occurs as the first to improve on linear estimation \cite[Corollary~2]{degree}. For some $\gamma$ the linear rule is minimax among all rules \cite[Theorem~1]{degree}. Theorem~\ref{thm:poly} bounds the size of any improvement at a given degree and proves exact polynomial attainment in the sign model.

\paragraph{Finite populations with bounded values.}
Hull \cite[p.~3]{hull} and Sudijono, Dobriban and Tchetgen Tchetgen \cite[p.~5]{sudijono} recall the result of Hodges and Lehmann \cite{hodges} that affine shrinkage of the sample mean is minimax for a bounded population under simple random sampling. Both papers study average treatment effects with one potential outcome observed per unit. Hull obtains the optimal affine risk over all assignment laws in closed form \cite[Proposition~2]{hull}. The unrestricted risk was reduced to a finite convex program independently by Hull \cite[Theorem~1]{hull} and by Sudijono et al.\ \cite[Theorems~2.2 and~2.3]{sudijono}. Independent fair assignment is optimal for both kinds of estimate. For more than two units the gap is strict, and the relative gain vanishes as the population grows \cite[Corollary~1 and Proposition~A.1]{hull}. These populations lie in boxes, so the ratio is at most $\pi/2$ \cite{means}.

\paragraph{Randomized information.}
In information-based complexity a randomized algorithm may choose its measurements and reconstruction at random. For a bounded linear map into a Hilbert space on a convex class with bounded image, the best deterministic affine error using $2n-1$ measurements is at most $(27/2)\sqrt n$ times the best root mean squared error of randomized algorithms using $n$ measurements \cite[Theorem~1.1]{knu2}. See \cite{knu1} for earlier bounds. With this freedom a scalar linear target can itself be measured. Our lottery fixes the measurements for both kinds of rule. Hinrichs et al.\ \cite{randominfo} study random measurements with worst case taken after the draw. For a scalar linear target that order of moves gives the last assertion of Theorem~\ref{thm:chain}.

\paragraph{Team decisions.}
View draw $i$ as a team member who sees $A_ip$ and shares the team's quadratic cost $\rho(a,p)$. With all $\pi_i>0$ the cost is strictly convex in the decisions. In the game on the whole state space, linear rules minimize $\sup_{p\ne0}\rho(a,p)/\lVert p\rVert_2^2$ \cite[Theorem~1]{gb}. See also \cite[(6.1) and Theorem~4]{gattami}. Here we minimize $\sup_{p\in K}\rho(a,p)$ on a compact set, and even affine rules can lose the factor $d$.

\paragraph{Surveys.}
Estimating the joint distribution of variables that are never observed together is the subject of statistical matching \cite{dorazio,conti}. In a split questionnaire \cite{raghunathan} each respondent answers only some of the components. In the common design with three forms any two of three blocks of questions are asked together and the three blocks never are \cite[p.~2]{ncses}. So the tables of pairs can be estimated and the table of all three cannot, as in the survey of Section~\ref{sec:intro} before a table is lost. For reversal-symmetric tables, the interval of Section~\ref{sec:intro} is the classical range of a joint probability given its margins \cite[(11)]{conti}. Under this symmetry, conditional independence gives the product estimate. The estimate of the hidden correlation is the product of the two observed correlations. This is the midpoint of the range allowed by positive semidefiniteness \cite[(18)]{conti}, which can be wider than the range for binary answers. Nunley \cite{nunley} asks how many alternatives must be observed together to recover choices linked by a common ranking.

\section{Open questions}\label{sec:open}
\begin{enumerate}\setlength{\itemsep}{2pt}
\item \emph{Classes symmetric about the origin.} Let $s_d$ be the supremum of $L/R$ over compact convex classes $K=-K$ with $d\ge2$ possible reports and $R>0$. By Section~\ref{sec:symmetric}
\[
 \max(d/2,\,8/5)\le s_d\le(1/2+\sqrt2/3)d .
\]
What is $s_2$, and how does $s_d/d$ behave as $d$ grows?
\item \emph{Populations of a fixed size.} For odd $r\ge5$ with at least three tables at risk, determine when the lower bound in Proposition~\ref{prop:finite}(c) is attained. For fixed $r$, does it hold with equality for every lottery once $q$ is large enough?
\item \emph{Polynomial minimax rules.} For odd $r$ with all $r$ losses equiprobable, is the $r^{1/4}$ lower bound in Theorem~\ref{thm:poly} of the right order?
\item \emph{Tables estimated from samples.} On draw $i$ sample $n$ independent respondents from the population. For each, independently of the answers and of the other respondents, choose an arriving table with fixed known positive probabilities and observe its label and the respondent's cell. Write $L_n$ and $R_n$ for the minimax risks of rules affine in the joint frequencies of labels and cells and of arbitrary rules, respectively. Write $L_{n,i}$ and $R_{n,i}$ for these risks on draw $i$ alone.

On a nonempty compact convex class of populations, the law of one observation is linear in the population, so $L_{n,i}\le(1+\sqrt e)^2 R_{n,i}$ by \cite[arXiv version, Theorem~1]{polyanskiy}. For positive cell probabilities a similar comparison holds for confidence radii at any fixed confidence above $3/4$ \cite[Examples~1 and~4, Theorem~3.2 and Remark~3.3]{juditsky}. As in Theorem~\ref{thm:chain},
\[
 L_n\le\sum_i\pi_i L_{n,i}\le(1+\sqrt e)^2\sum_i\pi_i R_{n,i}\le(1+\sqrt e)^2 dR_n .
\]

In the surveys of Theorem~\ref{thm:panels} with $d$ equally likely losses, $L_1/R_1=1$ since every rule is linear in the frequencies of a single observation. For each fixed survey $L_n/R_n\to d$. Indeed, the exact tables can simulate a sample. Taking the mean estimate preserves affinity for affine rules and cannot increase squared risk, so $L_n\ge L$ and $R_n\ge R$. Conversely, divide each joint frequency by its table selection probability and apply the optimal affine and polynomial rules of Theorems~\ref{thm:panels} and~\ref{thm:poly}. These inputs are bounded and unbiased with variance $O(1/n)$. The squared errors have bounded second derivatives on a fixed box containing all inputs, uniformly over populations. Thus Taylor's formula gives $L_n\le L+O(1/n)$ and $R_n\le R+O(1/n)$. What is the best general bound on the ratio, and how does it depend on $n$?
\end{enumerate}

\appendix
\section{Three questions with a fixed number of respondents}\label{app:fixed}

\begin{proof}[Proof of Proposition~\ref{prop:finite}(e)]
By parts (b)--(d) it remains to treat $q=2m$ with $m\ge3$ odd. We reduce the problem to predicting one missing odd integer from the other two. At $m=3,5$ we solve the reduced problem directly. For $m\ge7$, rounding a product works with a single exception in absolute values.

\paragraph{The possible reports.}
Write $x_0,\ldots,x_3$ for the counts of the four types in Proposition~\ref{prop:three}. Table $i$ has agreement count $x_0+x_i$. Since both margins split evenly, the two diagonal entries in counts are equal and so are the other two entries. Thus the table is equivalent to the odd integer
\[
 y_i=x_0+x_i-m,\qquad -m\le y_i\le m.
\]
The three numbers $y_i/m$ are the pairwise correlations. Without the restriction on counts their range is the tetrahedron spanned by the four sign triples of product one, a case of the Bernoulli correlation polytope \cite[Theorems~1 and~2]{hubermaric}. In counts, the exact conditions on an odd triple are
\begin{equation}\label{eq:odd}
 2x_0=m+y_1+y_2+y_3\ge0,\qquad
 2x_i=m+2y_i-y_1-y_2-y_3\ge0\quad(1\le i\le3).
\end{equation}
Indeed these equations give integers of the same parity summing to $2m$. For even counts use opposite patterns in pairs within each type. For odd counts first take one pattern of each type with answer product $+1$. These four split each question evenly, and the remaining counts are even.

On losing table $i$, predict $y_i$ from the other two and substitute in \eqref{eq:odd} to estimate $x_0$. This is a bijection between real-valued rules in the two problems. The least worst weighted sum of squared prediction errors for the $y_i$ is $4q^2 R_q=t^2$. The conditions \eqref{eq:odd} are invariant under changing the signs of any two coordinates. Our upper bounds use predictions of the form
\[
 \operatorname{sgn}(y_jy_l)\,F_i(|y_j|,|y_l|),
\]
for a visible pair $y_j,y_l$, where the two arguments keep their labels. Our lower bounds allow arbitrary rules. Write $\delta=\operatorname{sgn}(y_1y_2y_3)$. At magnitudes $a\ge b\ge c$, feasibility is $a+b-\delta c\le m$ by \eqref{eq:odd}. The squared prediction error for the coordinate of magnitude $a$ is $(a-\delta F_i(b,c))^2$, and likewise for the others.

\paragraph{Six respondents.}
For $m=3$ the possible triples of magnitudes are $(1,1,1)$ with either sign product, and $(3,1,1),(3,3,3)$ with positive sign product. Let $A_i$ be any rule's prediction for $y_i$ when both other coordinates are $-1$. A bound $t^2$ on the risk requires $\omega_i(3-A_i)\le t$ when $y_i=3$ and both others are $-1$, hence $\omega_i|1+A_i|\ge(4\omega_i-t)_+$. The triple $(-1,-1,-1)$ therefore requires $\sum_i(4\omega_i-t)_+^2\le t^2$.

At the unique nonnegative root with equality, $t\ge2\max_i\omega_i$. Use $F_i(1,1)=A_i$ with $\omega_i(1+A_i)=(4\omega_i-t)_+$, ignoring draws of zero probability. Whenever a magnitude $3$ is visible use the other visible magnitude, which is exact. This meets the bounds just used, with $\omega_i|3-A_i|\le t$. At $(1,1,1)$ with positive sign product, each $\omega_i|1-A_i|=|2\omega_i-(4\omega_i-t)_+|$ is at most $t/2$. This proves the formula.

\paragraph{Ten respondents.}
For $m=5$, either sign product is possible at $(1,1,1)$ and $(3,1,1)$. The remaining possibilities are $(3,3,1),(3,3,3),(5,1,1),(5,3,3),(5,5,5)$, all with positive sign product. For any rule let $A_i$ be its prediction for $y_i$ when both other coordinates are $1$, and $-B_{ij}$ its prediction for $y_j$ when $y_i=-3$ and the other visible coordinate equals $1$.

By part (c), $t\ge4\max_i\omega_i$. At $(5,1,1)$ we need $\omega_i(5-A_i)\le t$, so $\omega_i|3+A_i|\ge(8\omega_i-t)_+$. Put $s_{ij}=\omega_j(1+B_{ij})$. The triple $(-3,1,1)$ with the $-3$ in position $i$ gives the first inequality of \eqref{eq:ten}. The errors of the two negative entries at $(-3,-3,1)$ give the second. Moving $s_{ij}$ into $[0,4\omega_j]$ by nearest-point projection preserves both inequalities.

Conversely, take any feasible $t$ and array in \eqref{eq:ten}. When $\omega_i<t/5$, decrease each $s_{ij}$ greater than $2\omega_j$ to $2\omega_j$. This preserves the first inequality. In the second, a changed term is at most $4\omega_j^2\le t^2/4$, and the other term is at most $16\omega_i^2\le16t^2/25$. On positive-probability draws use $F_i(1,1)=A_i$ and take $F_j$ equal to $B_{ij}$ when the magnitudes seen are $3$ in position $i$ and $1$ in the remaining position. Set
\[
 A_i=(5-t/\omega_i)_+,\qquad B_{ij}=s_{ij}/\omega_j-1,\qquad F_i(3,3)=1 .
\]
When a $5$ is visible, use the other visible magnitude. We have $0\le A_i\le1$ and $-1\le B_{ij}\le3$.

At $(3,3,1)$ the error for the one vanishes and the second inequality of \eqref{eq:ten} handles the threes. At $(3,1,1)$ with negative sign product and $\omega_i\ge t/5$ for the position of the three, the first inequality applies with $\omega_i(3+A_i)=8\omega_i-t$. For smaller $\omega_i$ the three contributes at most $(3t/5)^2$ and each one contributes at most $(t/2)^2$ by the decrease of $s_{ij}$. These same bounds work for the positive sign product, since $\omega_i(3-A_i)\le3t/5$ and $\omega_j|1-B_{ij}|\le2\omega_j$. At $(1,1,1)$ and $(3,3,3)$ each weighted absolute error is at most $2\omega_i\le t/2$. With a five present only its prediction can err, by at most $t/\omega_i$ on a positive-probability draw. This proves sufficiency.

\paragraph{An integer rule for all larger odd $m$.}
Let $m\ge7$. In every position use the same function
\[
 F(b,c)=
 \begin{cases}
 -1 &\text{if }\{b,c\}=\{m-2,1\},\\
 1+2\lfloor bc/(2m)\rfloor &\text{otherwise}.
 \end{cases}
\]
The second line rounds $bc/m$ to the nearest odd integer. There is no tie since $bc$ is odd. Without rounding or the exception this would be the product rule of Proposition~\ref{prop:three}. The predictions are odd, so the resulting estimates of $x_0$ are integers. We claim
\begin{equation}\label{eq:rounded}
 (a-\delta F(b,c))^2+(b-\delta F(c,a))^2+(c-\delta F(a,b))^2\le(m-1)^2 .
\end{equation}
This gives $q^2 R_q\le\max_i\pi_i\,(m-1)^2/4$, meeting part (c).

If $a=m$ we have $\delta=1$ and $b=c$. Only the prediction of $a$ can err, and $1\le F(b,b)\le m$. If $a=m-2$ and $\delta=-1$ then $b=c=1$. The exception predicts both ones exactly, and the first error has magnitude $m-1$. If $a=m-2$ and $\delta=1$, then $b-c$ is zero or two. The first error has magnitude at most $m-3$, since $F(b,c)$ lies between $1$ and $m$ unless $(b,c)=(m-2,1)$, which violates $b-c\le2$. For every positive odd $u\le m-2$ the value $F(m-2,u)$ is $u$ or $u-2$. Hence the other errors have magnitudes at most $4$ and $2$, respectively. We have $(m-3)^2+20\le(m-1)^2$.

Suppose $a\le m-4$. For the five small sizes the following finite calculation uses only the two lines defining $F$. For each odd $1\le c\le b\le a\le m-4$, take each $\delta=\pm1$ with $a+b-\delta c\le m$ and sum the three squares in \eqref{eq:rounded}.
\[
 \begin{array}{c|rrrrr}
 m&7&9&11&13&15\\ \hline
 \text{number of cases}&7&16&29&47&71\\
 \text{largest sum}&36&56&88&132&176
 \end{array}
\]
For $m\ge17$ the exception cannot occur in this range of $a$. Rounding adds at most $\sqrt3$ to the Euclidean length of the three errors. We bound the length before rounding by $m-11/4$.

Set $z=1-a/m$, $u=(b+\delta c)/(2m)$ and $v=(b-\delta c)/(2m)$. Then $4/m\le z\le1$, $0\le u\le 1-z$ and $0\le v\le z/2$. Before rounding, the sum of squares divided by $m^2$ is
\[
 (1-z-u^2+v^2)^2+2z^2u^2+2(2-z)^2v^2.
\]
It is increasing in $v^2$ and convex in $u^2$. At $v=z/2$ the two endpoint values for $u$ are
\[
 P(z)=\frac{(2-z)^2(9z^2-4z+4)}{16},\qquad
 P(z)+\frac{(1-z)^2(5z^2-2)}2 .
\]
Since $P'(z)=(z-2)(3z-2)^2/4$, for $z\ge1/2$ both values are at most
\[
 P(1/2)+\tfrac32 z^2(1-z)^2\le177/256<(5/6)^2\le(1-11/(4m))^2 .
\]
For $z\le1/2$ both are at most $P(4/m)$. Taking square roots and using $\sqrt{1+x}\le1+x/2$ gives
\[
 m\sqrt{P(4/m)}
 =(m-2)\sqrt{1-4/m+36/m^2}
 \le m-4+22/m-36/m^2\le m-11/4 ,
\]
since $22/m-36/m^2$ decreases from a value below $5/4$ at $m=17$. This proves \eqref{eq:rounded}, as $\sqrt3<7/4$.
\end{proof}

\paragraph{Formal verification.}
The Lean~4 proofs with Mathlib \cite{lean,mathlib} cover the sharp risk comparison, the survey examples, the bounds for symmetric sets and the results on polynomial rules. They include the finite-population calculations in Tables~\ref{tab:three} and~\ref{tab:finite}. For the square in Section~\ref{sec:symmetric} they give the value of $L$, the maximum risk of the displayed rule and the extension to any number of reports. An independent calculation in rational arithmetic evaluates the risk at all $93$ vertices used in this example.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\begingroup
\small
\raggedright
\setlength{\bibsep}{1.5pt}
\interlinepenalty=10000

\endgroup
\end{document}